\documentclass[11pt,a4paper]{article}
\usepackage[margin=30mm,top=27mm,bottom=28mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage[scaled=.89]{helvet}
\usepackage{amsmath,amssymb,amsthm,microtype,booktabs,fancyhdr,xcolor}
\usepackage{tikz}
\usetikzlibrary{plotmarks}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{charcoal}{gray}{.16}
\definecolor{slate}{gray}{.32}
\hypersetup{pdftitle={Smallest enclosing copies of triangles and regular polygons},
 pdfauthor={Mack Grenfell},pdfsubject={Geometric probability and random convex hulls},
 linkcolor=black,citecolor=black,urlcolor=black}
\pdftrailerid{}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}%
  {-3.5ex \@plus -1ex \@minus -.2ex}{2.3ex \@plus .2ex}%
  {\normalfont\Large\bfseries\color{charcoal}}}
\makeatother
\newtheoremstyle{paper}{8pt}{8pt}{\itshape}{}{\color{charcoal}\bfseries}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\cyc}{\mathrm{cyc}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\intr}{\operatorname{int}}

\begin{document}
\thispagestyle{plain}
\begingroup
\centering
{\fontsize{22}{26}\selectfont\bfseries\color{charcoal}Smallest enclosing copies of\\
triangles and regular polygons\par}
\vspace{8pt}
{\large Mack Grenfell\par}
\vspace{2pt}
{\small 16 December 2026\par}
\endgroup\vspace{12pt}
\begingroup\small\leftskip=1.5em\rightskip=1.5em\noindent
\textsc{Abstract.}
How often does a smallest similar copy enclosing $n$ random points fit
inside the original polygon? Starting from Jandhyala's limiting formulas,
we prove his triangle conjecture and give sharp bounds at every distance
from the equilateral shape. For a regular $q$-gon one cotangent sum gives
the limit as $n\to\infty$. Its odd and even subsequences decrease to
$17/192+(\log 2)/12$ as $q\to\infty$. Reversing the limits gives $1/2$,
as does letting both parameters grow with $n=o(q^2)$. For every convex
polygon the limiting probability belongs to the field generated by its
vertex coordinates.\par\endgroup

\section{The probability of fitting}

Let $K$ be a convex polygon with nonempty interior. Draw $n\ge2$
independent points uniformly in $K$. Minimise $\lambda>0$ over all
copies $\lambda R_\theta K+c$ containing the points, where $R_\theta$
is a rotation and $c$ a translation. Write $P_n(K)$ for the probability
that \emph{some} minimising copy lies in $K$. Jandhyala
\cite[Theorems 1 and 10]{J} proved that $p(K)=\lim_{n\to\infty} P_n(K)$
exists and gave integral formulas for it. We use those formulas from
the preprint for fixed polygons. The uniform disk comparison in
Theorem~\ref{th:disk} is independent of them.

\begin{theorem}\label{th:triangle}
On nondegenerate triangles the range is $[13/48,25/72)$.
The equilateral triangle is the unique minimiser up to similarity.
The upper endpoint is approached by isosceles triangles with apex
angle tending to $\pi$.
\end{theorem}

\begin{theorem}\label{th:poly}
For a regular $q$-gon put $p_q=p(K)$, $e=\mathbf1_{\{2\mid q\}}$,
$L=17/192+(\log 2)/12$. Then
\[
 p_q=L+\frac{\pi^2L+4e}{3q^2}
        +\frac{\pi^2(1-3e)}{18q^3}+O(q^{-4}).
\]
For every $q\ge3$, $p_q>p_{q+2}>L$. For every odd $q\ge5$,
$p_q<p_{q+1}<p_{q-1}$.
\end{theorem}

Theorem~\ref{th:triangle} settles \cite[Conjecture 4]{J}.
Theorems~\ref{th:poly} and~\ref{th:sum} answer the questions on
regular polygons in \cite[Section 9]{J}.
Both families lead to the same absolute moment of three independent
uniform variables. Section~\ref{sec:disk} shows why the order of limits matters.
\newcommand{\rawodd}{(3,0.270833333) (5,0.173340720) (7,0.158440087) (9,0.153232037) (11,0.150791293) (13,0.149449144) (15,0.148631476) (17,0.148096252) (19,0.147726723)}
\newcommand{\raweven}{(4,0.250000000) (6,0.193287037) (8,0.173075247) (10,0.163592941) (12,0.158389884) (14,0.155228287) (16,0.153163781) (18,0.151741412) (20,0.150719893)}
\newcommand{\scaledodd}{(3,1.120764615) (5,0.675919702) (7,0.594671589) (9,0.561176511) (11,0.542970746) (13,0.531540795) (15,0.523697553) (17,0.517980642) (19,0.513627651)}
\newcommand{\scaledeven}{(4,1.659137093) (6,1.691391792) (8,1.713364163) (10,1.728900953) (12,1.740377057) (14,1.749173717) (16,1.756121481) (18,1.761743669) (20,1.766384631)}

\newcommand{\scatter}[2]{%
  \draw[black,line width=.8pt] plot[mark=*,mark size=1.55pt] coordinates {#1};
  \draw[slate,line width=.8pt,dash pattern=on 4pt off 2pt]
    plot[mark=square*,mark size=1.55pt,mark options={solid,fill=white}] coordinates {#2};}
\newcommand{\ticks}[1]{%
  \foreach \j in {3,6,10,14,18,20}{\node[below,text=slate] at (\j,#1) {\j};}}
\begin{center}
\begin{tikzpicture}[font=\sffamily\footnotesize]
\begin{scope}[x=9.45pt,y=610pt]
\node[anchor=west,font=\small] at (2.7,.296) {$p_q$};
\foreach \a in {.20,.25}{
  \draw[slate!20] (3,\a)--(20,\a);
  \node[left,text=slate] at (3,\a) {\a};}
\draw[slate,densely dotted,line width=.48pt] (3,.146304)--(20,.146304);
\node[left,text=slate] at (3,.146304) {$L$};
\scatter{\rawodd}{\raweven}
\ticks{.139}
\end{scope}
\begin{scope}[shift={(221pt,62pt)},x=9.45pt,y=55pt]
\node[anchor=west,font=\small] at (2.7,2.16) {$q^2(p_q-L)$};
\foreach \a/\b in {1.81465/1.815,.48132/.481}{
  \draw[slate,densely dotted,line width=.48pt] (3,\a)--(20,\a);
  \node[left,text=slate] at (3,\a) {\b};}
\scatter{\scaledodd}{\scaledeven}
\node[below,text=charcoal] at (12,1.66) {even};
\node[above,text=charcoal] at (12,.62) {odd};
\ticks{.415}
\end{scope}
\end{tikzpicture}
\par\smallskip
\parbox{\textwidth}{\small\textsc{Figure 1.} Values from \eqref{eq:sum} for odd $q$
(circles) and even $q$ (squares). Scaling the excess over $L$ by $q^2$
separates the two limits by exactly $4/3$.}
\end{center}

\newpage
\section{A sharp comparison on the disk of triangles}

For independent $U,V,W$ uniform on $[-1,1]$ put
$F(a,b,c)=\E|aU+bV+cW|$. For positive $a,b,c$, let $S=a+b+c$ and
$D=4(ab+bc+ca)-S^2$. By symmetry take $c=\max(a,b,c)$. Then
\begin{equation}\label{eq:F}
 F(a,b,c)=
 \begin{cases}
 S/3-D^2/(48abc),&c\le S/2,\\
 c/2+(a^2+b^2)/(6c),& c\ge S/2 .
 \end{cases}
\end{equation}
In the first case integrate $2(aU+bV+cW)_+$ successively in
the three variables. The corner values give
$(S^4-\sum_{\cyc}(S-2a)^4)/(96abc)$, which expands as claimed.
In the second case integrate first in $W$.

Normalise the \emph{squared} side lengths $x,y,z$ to sum to one.
Jandhyala's Corollary 2 reads
\[
 p=\tfrac12\sum_{\cyc} x\,\E\big(1-(yV+zW)^2/x^2\big)_+
   =F(x,y,z).
\]
Indeed $\E[U\sgn(xU+t)]=(1-t^2/x^2)_+/2$ for fixed $t$.
Summing the three signed terms gives the absolute value.
The function $F$ is strictly convex on the plane $x+y+z=1$. Two distinct
coefficient vectors there are linearly independent, so their linear
forms have opposite signs on an open subset of the cube.

Write $Q=xy+yz+zx$ and $r^2=4-12Q=6\sum_{\cyc}(x-1/3)^2$.
Heron's formula identifies labelled shapes up to reflection with the disk $r<1$ in the
plane. Indeed its coordinates are positive and $4Q-1>0$ exactly
expresses the strict triangle inequalities for their square roots.

\begin{proposition}\label{prop:sharp}
At fixed $0<r<1$, order $x\le y\le z$. The probability increases
strictly with $z$. The sharp bounds on $p-13/48$ are
\[
 \frac{r^2(5+4r)}{16(2+r)^2}
 \ \le\ p-\frac{13}{48}\ \le\
 \begin{cases}
 r^2(5-4r)/(16(2-r)^2),& r\le1/2,\\
 (28r^2-7r+1)/(144(1+r)),& r\ge1/2 .
 \end{cases}
\]
Equality on the left means $y=z$, and on the right $x=y$.
\end{proposition}

\begin{proof}
For fixed $Q$ the sorted arc runs from $z=(2+r)/6$ at $y=z$ to
$z=(1+r)/3$ at $x=y$, as follows by solving for $x,y$.
For $z\le1/2$, \eqref{eq:F} increases with $xyz=z(z^2-z+Q)$,
whose derivative is $(z-x)(z-y)$. For $z\ge1/2$ we have
$6p=2z+(1-2Q)/z$, strictly increasing since $1-2Q<1/2$.
Substitution gives the bounds.
\end{proof}

At the centre $p=13/48$, the unique minimum by symmetry and strict
convexity. Hence $p$ increases strictly along each radius, in particular
along $x=y\le z$, which gives the upper envelope.
Its limit is $25/72$, proving Theorem~\ref{th:triangle} by continuity.

\newpage
\section{From the prism to triples and opposite pairs}

Set $\delta=\pi/q$. Let $v_i$ be four independent uniform $q$th roots
of unity in $\R^2$, and $h_i$ independent uniform heights on $[-1,1]$,
independent of the directions. For $T=\conv\{(v_i,h_i):1\le i\le4\}$,
Jandhyala's Corollary 3 gives
\begin{equation}\label{eq:prism}
 p_q=q\tan\delta\ \E[\vol(T)\mathbf1_{\{0\in\intr T\}}]
          +\frac{8e}{3q^2}.
\end{equation}
Let $\mathcal G$ be the ordered triples of positive angles $A,B,C$
summing to $\pi$, each an integer multiple of $\delta$ with multiplier
of the same parity as $q$.

\begin{lemma}\label{lem:triple}
With $F$ as in \eqref{eq:F},
\begin{equation}\label{eq:triple}
 p_q=\frac{2\tan\delta}{3q}
      \sum_{\mathcal G} F(\sin A,\sin B,\sin C)
      +\frac{2e(q+2)}{3q^2}.
\end{equation}
\end{lemma}

\begin{proof}
Fix the directions. Unless their convex hull contains zero in its
planar interior the contribution vanishes. Otherwise the matrix $M$
with columns $(1,v_i)$ has rank three and
\[
 \{w\ge0:Mw=(1,0,0)^\top\}=[l,r]
\]
is a nontrivial segment. A positive solution exists since one may
give each index a small mass and absorb the displacement inside the
hull. Each endpoint has independent supporting columns, since a
dependence on its support allows perturbation in both directions.
Conversely every feasible point with independent support is an endpoint.
Thus the supports are either strict triangles around zero or antipodal
pairs. Indices are distinguished even when directions coincide.

For each endpoint $l$ orient the vector $d_l$ of signed maximal minors
of $M$ to be a positive multiple of $l-r$, so $d_r=-d_l$.
The volume is $|d_l\cdot h|/6$. Almost surely zero is interior
exactly when $l\cdot h$ and $r\cdot h$ have opposite signs.
Indeed this is the condition for a positive solution at height zero,
apart from the null hyperplanes of equality or degeneracy.
The volume times the indicator therefore equals
\begin{equation}\label{eq:endpt}
 \frac1{12}\sum_{w\in\{l,r\}} (d_w\cdot h)\sgn(w\cdot h).
\end{equation}

\paragraph{Three indices.}
Suppose $l$ uses indices $1,2,3$ in counterclockwise order. Put
$\alpha_1=[v_2,v_3]$ and cyclically, with brackets denoting planar
determinants. All three are positive and $l$ is proportional to
$(\alpha_1,\alpha_2,\alpha_3,0)$. This endpoint occurs for every
$v_4$. Since $(d_l)_4<0$, the first coordinate is
$[v_2,v_3]+[v_3,v_4]+[v_4,v_2]$, and similarly for the next two.
Averaging in $v_4,h_4$ thus replaces $d_l\cdot h$ by
$\sum_{i=1}^3\alpha_i h_i$.
\newpage
Given this strict triple, its mean contribution is $F(\alpha_1,\alpha_2,\alpha_3)/12$. There are four choices
of omitted index. Fix the first direction of the remaining three by
rotation and order the next two in either order. The three cyclic gaps
are less than $\pi$ precisely for a strict triple. Their supplements
run through $\mathcal G$ once for each order, and their sines give
the $\alpha_i$ up to permutation. The multiplier in \eqref{eq:prism}
is thus $q\tan\delta\cdot(4/12)\cdot(2/q^2)$, as required.

\paragraph{Two indices.}
For even $q$ consider the support $\{1,2\}$. With probability $1/q$
the two directions are opposite. Rotate them to $(1,0),(-1,0)$.
Writing $s_i$ for the second coordinate of $v_i$, we need $s_3s_4<0$
for planar interior. Now $l=(1/2,1/2,0,0)$ and
\[
 (d_l)_3=-2|s_4|,\qquad (d_l)_4=-2|s_3|.
\]
Since the coordinates of $d_l$ sum to zero and
$\E[h_1\sgn(h_1+h_2)]=1/3$, the mean endpoint term is
$(|s_3|+|s_4|)/18$. The positive $s_i$ values sum to $\cot\delta$
over the upper half of the grid. Counting the six index pairs gives
\[
 q\tan\delta\cdot\frac6{18q}\cdot
 \frac{4(q/2-1)\cot\delta}{q^2}
 =\frac{2(q-2)}{3q^2}.
\]
Adding $8/(3q^2)$ in \eqref{eq:prism} gives \eqref{eq:triple}.
\end{proof}

\section{A single cotangent sum}\label{sec:sum}

\begin{theorem}\label{th:sum}
Let $m=\lfloor(q-1)/2\rfloor$ and $\delta=\pi/q$. Then
\begin{equation}\label{eq:sum}
\begin{aligned}
 p_q&=\frac{\tan\delta}{6q}\sum_{j=1}^{m} j\cot(j\delta)+B_q,\\
 B_q&=
 \begin{cases}
 \dfrac{\sec\delta}{8}
 +\left(\dfrac1{12q}-\dfrac7{192}\right)\sec^2\delta,&q\text{ odd},\\[5pt]
 \dfrac18+\left(\dfrac1{12q}-\dfrac7{192}\right)(1-\tan^2\delta)
 +\dfrac4{3q^2},&q\text{ even}.
 \end{cases}
\end{aligned}
\end{equation}
In particular $p_q\in\mathbb Q(\cos(2\pi/q))$.
\end{theorem}

For the field assertion, write $\tan\delta\cot(j\delta)$ as
$\sin(2\delta)\sin(2j\delta)/[(1+\cos(2\delta))(1-\cos(2j\delta))]$
and use the product-to-sum identity.
For odd $q$, $\cos\delta=-\cos((q-1)\delta)$.
For instance,
\[
 p_5=\frac{37\sqrt5-55}{160},\quad
 p_6=\frac{167}{864},\quad
 p_8=\frac{35-13\sqrt2}{96}.
\]

\newpage
\begin{proof}[Proof of \eqref{eq:sum}]
Put $a=\sin A$, $b=\sin B$, $c=\sin C$ and $x=\cos A$.
These three sines are proportional to the sides of a triangle.
The first line of \eqref{eq:F} gives
\begin{equation}\label{eq:cyc}
 48F(a,b,c)=\sum_{\cyc}
 \left(12a-\frac{(x-4)(b^2+c^2)+6bc}{a}\right).
\end{equation}
To check the expansion, replace $x$ by $(b^2+c^2-a^2)/(2bc)$
and multiply through by $abc$.

Fix $A=\pi-2j\delta$ with $1\le j\le m$ and set $u=2j\delta$.
For odd $q$ the values of $B$ are $(2k+1)\delta$ for $0\le k<j$.
For even $q$ they are $2k\delta$ for $1\le k<j$ (none for $j=1$).
Thus there are $N=j-e$ terms and the cosine progression sums to
\[
 H=\sum_B\cos(2B-u)=a\,C_q+ex,\qquad
 C_q=\begin{cases}\csc(2\delta),&q\text{ odd},\\
                   \cot(2\delta),&q\text{ even}.\end{cases}
\]
Indeed the odd grid sums to $\sin u/\sin(2\delta)$, while the even
interior grid sums to $\sin u\cot(2\delta)-\cos u$.
Since $\sum_B (b^2+c^2)=N+xH$ and $2\sum_B bc=H+xN$,
the sum of the displayed cyclic summand in \eqref{eq:cyc} is
\[
\begin{aligned}
 12Na-\frac{4(x-1)N+(x-1)(x-3)H}{a}
 &=12ja+4j\cot(j\delta)\\
 &\quad-C_q(x-1)(x-3)-e(16-x)a.
\end{aligned}
\]
Here $(1-x)/a=\cot(j\delta)$. All three cyclic sums over
$\mathcal G$ agree. We need only
\[
\begin{aligned}
 \sum_{j=1}^m j\sin(2j\delta)
 &=\frac q4
 \begin{cases}\csc\delta,&q\text{ odd},\\ \cot\delta,&q\text{ even},\end{cases}\\
 \sum_{j=1}^m (x-1)(x-3)&=\frac{7q}{4}-4,\qquad
 \sum_{j=1}^m(16-x)a=16\cot\delta\quad(q\text{ even}).
\end{aligned}
\]
The first follows by telescoping after multiplying by $2\sin\delta$.
For the second, sum $(1+\cos(2j\delta))(3+\cos(2j\delta))$
over a full period, remove the term $8$ at zero and halve.
For even $q$ the unpaired term at $q/2$ vanishes.
The last uses $\sum_j\sin(4j\delta)=0$ for even $q$.

Consequently \eqref{eq:triple} becomes
\[
 p_q=\frac{\tan\delta}{24q}
 \left(12\sum_j ja+4\sum_j j\cot(j\delta)
 -C_q(7q/4-4)-16e\cot\delta\right)+\frac{2e(q+2)}{3q^2}.
\]
Simplifying yields \eqref{eq:sum}.
\end{proof}

\newpage
\section{The limit and the parity effect}\label{sec:limit}

The factor $j$ in \eqref{eq:sum} removes the pole of the cotangent.
Put $f(x)=x\cot(\pi x)$, continued by $f(0)=1/\pi$, and
\[
 H_q=\frac1q\left(\frac{f(0)}2+\sum_{j=1}^m f(j/q)\right).
\]
Here $f(1/2)=0$. Integration by parts gives
\[
 \int_0^{1/2}f(x)\dd x
 =-\frac1{\pi^2}\int_0^{\pi/2}\log(\sin u)\dd u
 =\frac{\log 2}{2\pi}.
\]
The last equality follows by adding the reflected integral and using
the double-angle identity.

\begin{lemma}\label{lem:em}
For all $q\ge3$,
\[
 H_q=\frac{\log 2}{2\pi}+\frac{\pi(1-3e)}{48q^2}+R_q,
 \qquad |R_q|\le\frac{\pi^3}{360q^4}.
\]
\end{lemma}

\begin{proof}
The right endpoint of the sum has grid phase
$\rho=\{q/2\}$, either $0$ or $1/2$.
Euler--Maclaurin through order four gives the first correction
\[
 \frac{B_2(\rho)f'(1/2)-B_2(0)f'(0)}{2q^2}
   =\frac{\pi(1-3e)}{48q^2}.
\]
Indeed $B_2(t)=t^2-t+1/6$, $f'(0)=0$ and $f'(1/2)=-\pi/2$.
The third Bernoulli polynomial vanishes at both phases. For clarity,
the formula follows by integrating $(\{qx\}-1/2)f'(x)/q$ over
$[0,1/2]$, which gives $H_q-\int f$ by summing over grid cells.
Integrating by parts with the periodic Bernoulli polynomials then
gives the displayed correction and the error bound
\[
 |R_q|\le
 \frac{|f'''(1/2)|+|f'''(0)|+\int_0^{1/2}|f^{(4)}(x)|\dd x}
      {720q^4},
\]
using $|B_4(t)|=|t^2(1-t)^2-1/30|\le1/30$ on $[0,1]$.

Now $f^{(4)}\le0$. To see this set $g(t)=1-t\cot t$.
The equation $tg'=t^2-g+g^2$ recursively gives positive coefficients
for every positive even power in its Taylor series, convergent for
$|t|<\pi$. Since $f(x)=(1-g(\pi x))/\pi$, the sign follows.
Finally $f'''(0)=0$ by evenness. Expanding $-(1/2+h)\tan(\pi h)$ gives
$f(1/2+h)=-\pi h/2-\pi h^2-\pi^3h^3/6+O(h^4)$, so $f'''(1/2)=-\pi^3$.
Hence $\int_0^{1/2}|f^{(4)}(x)|\dd x=\pi^3$ and $|R_q|\le\pi^3/(360q^4)$.
\end{proof}

Put $T=\tan\delta/\delta$, $Y=\sec\delta$ and $\eta=1-3e$.
Define $D_q=1+(1-2e)\tan^2\delta$ and
$A_q=(e+(1-e)Y)/8-7D_q/192$.
Substitution into \eqref{eq:sum} gives
\begin{equation}\label{eq:expand}
 p_q=A_q+\frac{D_q-T}{12q}+\frac{4e}{3q^2}
 +\frac{\log 2}{12}T+\frac{\eta}{288}\delta^2 T+\frac\pi6 T R_q .
\end{equation}

\newpage
\begin{proof}[Proof of Theorem~\ref{th:poly}]
We prove the explicit estimate
\begin{equation}\label{eq:bound}
 \left|p_q-L-\frac{a_e}{q^2}-\frac{b_e}{q^3}\right|
 \le\frac6{q^4}\qquad(q\ge6),\qquad
 a_e=\frac{\pi^2L+4e}{3},\quad b_e=\frac{\pi^2(1-3e)}{18}.
\end{equation}
For $0<\delta\le\pi/6$ use
\[
\begin{aligned}
 0&\le T-1-\delta^2/3\le .16\delta^4,& T-1&\le .4\delta^2,\\
 0&\le Y-1-\delta^2/2\le .24\delta^4,& Y-1&\le .57\delta^2,\\
 0&\le \tan^2\delta-\delta^2\le .8\delta^4,& T&\le1.11 .
\end{aligned}
\]
These bounds follow by evaluating the corresponding quotients at
$\pi/6$. Their Taylor coefficients are nonnegative by the differential
equations for tangent and secant, with convergence up to this point.

For even $q$, $A_q=17/192+7\tan^2\delta/192$. For odd $q$,
$192A_q=17+10(Y-1)-7(Y-1)^2$. Hence
\[
 \left|A_q-\frac{17}{192}-\frac{5+2e}{192}\delta^2\right|
 \le .030\delta^4.
\]
The two terms of opposite sign in the odd remainder are each bounded
in magnitude by $\max(10\cdot .24,7\cdot .57^2)\delta^4/192$.
Substituting into \eqref{eq:expand} gives the coefficients in
\eqref{eq:bound}. In units of $\delta^4$ the total error is at most
\[
 .030+\frac{.8+.16}{72}
 +\frac{.16\log 2}{12}+\frac{2\cdot .4}{288}
 +\frac{1.11}{1080}<.058<\frac6{\pi^4}.
\]

For $q\ge9$,
$q^4(q^{-2}-(q+2)^{-2})=4q^2(q+1)/(q+2)^2>2.9q$
and $q^4(q^{-3}-(q+2)^{-3})<6$.
Since $.48<a_0<.49$, $a_1>1.8$, $0<b_0<.55$ and
$-1.1<b_1<0$, it follows that
\[
 q^4(p_q-p_{q+2})>2.9q\,a_e-6.6e-12>0 .
\]
For odd $q\ge9$,
\[
 q^2(p_{q+1}-p_q)>1.8(.9)^2-.49-1.65/q-12/q^2>0 .
\]
The remaining comparisons follow from \eqref{eq:sum}. Each entry
below differs from $p_q$ by less than $10^{-5}$.
\begin{center}
\small
\begin{tabular}{@{}crrrrrrrr@{}}
\toprule
$q$ &3&4&5&6&7&8&9&10\\
\midrule
$p_q$&.27083&.25000&.17334&.19329&.15844&.17308&.15323&.16359\\
\bottomrule
\end{tabular}
\end{center}
For example, enclose $\pi$ between $3.14159265358979$ and
$3.14159265358980$, and bound sine and cosine by their alternating
series through degrees $19,21$ and $18,20$, respectively, at the
interval endpoints. Both subsequences strictly decrease to $L$.
\end{proof}

\newpage
\section{When the polygon approaches a disk}\label{sec:disk}

Let $D$ be the closed unit disk. Define $P_n(K)$ as before for any
compact planar convex body $K$. The following estimate compares the two fitting
probabilities at a fixed sample size. Its error bound is uniform even when
the sample size grows.

\begin{theorem}\label{th:disk}
Suppose $(1-\varepsilon)D\subseteq K\subseteq D$ and
$0<x=n\varepsilon\le1$. Uniformly in $K$ and $n\ge2$,
\[
 P_n(K)=\frac{n}{2n-1}
       +O\!\left(\sqrt{\varepsilon}+x(1+\log(1/x))\right).
\]
Thus for a regular $q$-gon $K_q$, $P_n(K_q)\to1/2$ whenever
$n,q\to\infty$ with $n=o(q^2)$. The iterated limits are
\[
 \lim_{n\to\infty}\lim_{q\to\infty}P_n(K_q)=\tfrac12,\qquad
 \lim_{q\to\infty}\lim_{n\to\infty}P_n(K_q)=L.
\]
\end{theorem}

Only the limit $L$ uses the polygon formula of \cite{J}.
Jandhyala anticipated the difference in \cite[Section 6]{J}.
We use the disk calculation of abacaba \cite{disk}. We give the angular
integral explicitly and then estimate how often two contacts are nearly
antipodal.

\begin{proof}
First, for a sample of positive diameter, the minimum exists by compactness.
Bounded scales bound the translations and the diameter bounds the scale away
from zero. Moving each point by at most $h$ changes the optimum by at most
$h/(1-\varepsilon)$ because $(1-\varepsilon)D\subseteq K$ and $K$ is convex.
The fit event is thus closed among such samples by compactness again.

\medskip
\noindent\textit{The disk law.}
For a uniform sample $X=(X_1,\ldots,X_n)$ in $D$ write $B(c,r)$ for
its smallest enclosing disk. The contact points $c+ru_i$, $|u_i|=1$,
have $0\in\conv\{u_i\}$, since otherwise a small shift decreases the radius.
Conversely this condition certifies optimality and uniqueness, as moving
the centre increases the distance to at least one contact.
Almost surely no four points are concyclic and no triangle is right.
The contacts are therefore a diameter pair or an acute triple.

For a given pair write $c\pm r(\cos t,\sin t)$, $0\le t<2\pi$,
with absolute Jacobian $4r$. For a specified triple use $c,r$ and its
three polar angles about $c$. Resolving each point's differential along
its radius and tangent gives absolute Jacobian
$r^3|\det[(u_i,1)]|=r^3(\sin A+\sin B+\sin C)$ on acute triples, where
$A,B,C<\pi$ are the successive angular gaps summing to $2\pi$.
At fixed $A$, $B$ ranges from $\pi-A$ to $\pi$. Including the two cyclic
orders and the initial angle, the integral of the sine sum is
\[
  2\cdot 2\pi\cdot 3\int_0^\pi A\sin A\dd A = 12\pi^2.
\]
Fix $k\in\{2,3\}$ with $k\le n$ and choose $k$ candidate contact
labels. For fixed radius $r$ the fitting centres have area
$\pi(1-r)^2$. Given these labelled points and a fitting candidate
disk, the remaining points independently lie in it with probability
$r^2$ each. Including the density $\pi^{-k}$ for the chosen points gives
\[
 P_n(D)=\left(8\binom n2+12\binom n3\right)
  \int_0^1 r^{2n-3}(1-r)^2\dd r=\frac{n}{2n-1}.
\]

\newpage
\noindent\textit{Contact directions.}
Put $d=\max\{s\ge0:sD\subseteq\conv\{u_i\}\}\le1$.
For the disk sample, whether or not its enclosing disk fits, we claim
\[
 \Pr(d=0)=O(1/n),\qquad \Pr(0<d\le t)=O(t)\quad(0<t\le1).
\]
Indeed $c\in D$ by the contact condition, and $r\le1$.
Each remaining point must lie in the
intersection of the two disks, whose relative area satisfies
\[
 \frac{|D\cap B(c,r)|}{\pi}\le \min(r^2,1-|c|/\pi)
 \le r\exp(-|c|/(2\pi)).
\]
To see the area loss, take $c$ horizontal. At every height in
$[-1/2,1/2]$, shifting a unit disk by $|c|\le1$ loses length $|c|$
from its chord in $D$. Shrinking the shifted disk can only increase that loss.

The Jacobians above are bounded. For $k=2,3$ with $k\le n$, the density
in the angles of the $k$ contacts, including the probability of having
that many contacts, is therefore bounded by a constant times
\[
 \binom nk \int_D\int_0^1
   r^{n-k}\exp\big(-(n-k)|c|/(2\pi)\big)\dd r\dd c
 =O(n^{k-3}),
\]
since the radial integral gives $(n-k+1)^{-1}$ and the integral over
$c$ is $O((n-k+1)^{-2})$ by polar coordinates ($\pi$ for $n=k$).
A pair has $d=0$. For a triple,
$d=\cos(\max(A,B,C)/2)$, so $d\le t$ forces a gap within
$2\arcsin t$ of $\pi$, a set of angular measure $O(t)$. This proves the claim.

\medskip
\noindent\textit{Comparing fits.}
On this same sample let $c'+\lambda R_\theta K$ be any minimiser.
By the disk inclusions, $r\le\lambda\le r/(1-\varepsilon)$.
For $v=c'-c$ some contact has $u_i\cdot v\le-d|v|$. Since
$|ru_i-v|\le\lambda$ and $\varepsilon\le1/2$,
\[
 |v|^2+2rd|v|\le\lambda^2-r^2\le 8r^2\varepsilon.
\]
Put $b=\min(\sqrt{\varepsilon},\varepsilon/d)$, taking
$b=\sqrt{\varepsilon}$ for a pair. Then $|v|\le4b$.
The copy fits if $|c'|+\lambda\le1-\varepsilon$ and can fit only if
$|c'|+(1-\varepsilon)\lambda\le1$. Since $\lambda-r\le2\varepsilon$
and $b\ge\varepsilon$, the two fit events can differ only when
$\big||c|+r-1\big|\le7b$. These bounds hold for every minimiser.

The contact set is locally constant off the null degeneracies, so the
contact data are measurable. Put $R=\max_i|X_i|$. For any measurable
set of $X/R$, dilation by $0<t\le1$ maps its samples onto those with
$R\le t$ and scales volume by $t^{2n}$. Hence given $X/R$, $R$ has
density $2nt^{2n-1}$ on $[0,1]$, $b$ is fixed and $|c|+r=RM$ for a fixed
$M\ge1$ since the disk contains the sample. The band has conditional
probability at most $\min(1,28nb)$. Pairs contribute $O(\sqrt{\varepsilon})$
by the first contact bound. For triples use
\[
 \int_{\{d>0\}}\min(1,x/d)\dd\Pr
 \le x+x\int_x^1\Pr(0<d\le t)t^{-2}\dd t=O(x(1+\log(1/x))).
\]
Finally conditioning all points to lie in $K$ changes a probability by
at most $1-(1-\varepsilon)^{2n}\le2x$. This proves the estimate.
For $K_q$ inscribed in $D$ take $\varepsilon=1-\cos(\pi/q)=O(q^{-2})$
and use Theorem~\ref{th:poly} for the other order of limits.
\end{proof}

\newpage
\section{The field of the probability}

\begin{theorem}\label{th:field}
Let $K$ be a convex polygon with vertices in $k^2$, where $k$ is
any subfield of $\R$. Then $p(K)\in k$. In particular, a polygon with
rational vertices has rational limiting probability.
\end{theorem}

\begin{proof}
Translate an interior point in $k^2$ to zero and discard redundant
vertices. Use counterclockwise edges $E_i$ of length $\ell_i$,
unit tangents $\tau_i$, outward unit normals $u_i$ and support
numbers $h_i$. On edge $i$ the coordinate $s=X\cdot\tau_i$ runs over
$[a_i,b_i]$. Define the three-dimensional polytope
\[
 P=\{(C,\theta): C\cdot u_i\le h_i+
                 \min(\theta a_i,\theta b_i)\text{ for all }i\}.
\]
Multiplying each inequality by $\ell_i$ puts it over $k$. It is bounded,
since summing these inequalities gives
$0\le 2|K|-|\theta|\sum_i\ell_i^2/2$ by telescoping
$\sum_i(b_i^2-a_i^2)=0$, and the normals positively span the plane.
Write $V=3\vol(P)/8$ and $W_i$ for one quarter of the area of its
image under $(C,\theta)\mapsto(C\cdot u_i,\theta)$.
Then $V,\ell_i W_i\in k$ by triangulation, scaling the first projection
coordinate by $\ell_i$.

For an ordered quadruple of edges, take the matrix $M$ with rows
$(h_i,u_i,-s_i)$, one position per occurrence. Write $J$ for the sum,
divided by $24$, of
\[
 \int |\det M|\,\mathbf1_{\{(1,0,0,0)\in\intr\operatorname{cone}(\mathrm{rows}\,M)\}}
       \dd s_1\cdots\dd s_4
\]
over all such quadruples, omitting those containing a repeated edge
and its opposite parallel. Each integral is over the four edge intervals.
Set $s_i=a_i+\ell_i t_i$ on each occurrence and absorb the Jacobian by
multiplying that row by $\ell_i$. The cone is unchanged. The new rows
are over $k$ with only the last entry depending affinely on $t_i$.
Thus the determinant and the Cramer numerators for the cone test are
affine over $k$. Where the determinant is nonzero the test is strict
positivity of the four coefficients. Cutting the unit cube by the
corresponding hyperplanes leaves integrals of affine functions on
polytopes over $k$. These lie in $k$ by triangulation, so $J\in k$.

For an ordered pair $i,\bar i$ of opposite parallel edges let
$I_i=[a_i,b_i]\cap[-b_{\bar i},-a_{\bar i}]$ and put
\[
 \sigma_i=\frac{\ell_i}2\int_{I_i}(s-a_i)(b_i-s)\dd s,\quad
 w_i=h_i+h_{\bar i},\quad
 S_i=\sum_j\ell_j(u_j\cdot\tau_i)_+.
\]
Then $\sigma_i,\ell_i w_i,\ell_i S_i\in k$. Indeed $\ell_i\tau_i$
and $\ell_i u_i$ lie in $k^2$. Projecting both edges onto these vectors
gives the endpoints of $\ell_i I_i$ when nonempty and the scaled width
$\ell_i w_i$ over $k$. In $\sigma_i$ substitute $t=\ell_i s$ and use
$\ell_i^2\in k$. For $\ell_i S_i$ take dot products of $\ell_j u_j$
with $\ell_i\tau_i$.

\newpage
In this notation Jandhyala's Theorem 10 for area one is
\[
 p(K)=VJ+\sum_{i,\bar i}\sigma_i w_i(W_i+S_i V).
\]
Indeed the translation region at scale $t$ and tilt $\theta$ in that
theorem is the slice of $tP$ at $\theta$. Integrating its area in
$\theta$ gives $t^3\vol(P)$, and integrating its width in direction
$u_i$ gives $4t^2 W_i$ by convexity. Integration against
$e^{-2t}\dd t$ gives precisely $V$ and $W_i$.

Finally under dilation by $\lambda$ the quantities
$V,J,\sigma_i,w_i,W_i,S_i$ have degrees $2,6,4,1,1,1$.
For $J$ the two scaled columns and four edge measures give degree six.
Applying the area-one formula with $\lambda=|K|^{-1/2}$ yields
\begin{equation}\label{eq:general}
 p(K)=\frac{VJ}{|K|^4}
 +\sum_{i,\bar i}\sigma_i w_i
 \left(\frac{W_i}{|K|^3}+\frac{S_i V}{|K|^4}\right).
\end{equation}
All terms lie in $k$ because $|K|,\ell_i^2\in k$.
\end{proof}

\begin{proposition}\label{prop:rect}
A rectangle with short-to-long side ratio $z$ has
\[
                 p=\frac14-\frac{(1-z^2)^2}{12}.
\]
Thus $p$ increases strictly with $z$ and has range $(1/6,1/4]$.
\end{proposition}

\begin{proof}
Choose horizontal and vertical lengths $a\ge b$ with $ab=1$.
At tilt $\theta$ the slice of $P$ has lengths
$a-b|\theta|,b-a|\theta|$ for $|\theta|\le z=b/a$ and is empty
otherwise. Integration gives
\[
 V=\frac{z(3-z^2)}8,\qquad W_x=\frac{az-bz^2/2}{2},\qquad
 W_y=\frac{bz-az^2/2}{2}.
\]
Here the subscripts label the normal axes.
Only quadruples using every edge contribute to $J$, since positive
balance of normals of full rank requires all four.
Let $X,Y$ sum the two independent uniform position coordinates on the
vertical and horizontal edges respectively, using the centre as origin.
Adding the rows in each opposite pair gives determinant magnitude
$|aY-bX|$. The cone test gives equal positive coefficients within
each pair and holds exactly when $XY<0$, up to null events. The four edge lengths multiply to one, so
by symmetry $J=(a\,\E|Y|+b\,\E|X|)/2=(a^2+b^2)/6$.

For vertical edges $(\sigma,w,S)=(b^4/12,a,a)$, with $a,b$ exchanged
for horizontal edges. Counting both orders, \eqref{eq:general} gives
\[
 p=VJ+\frac{ab^4}{6}(W_x+aV)+\frac{ba^4}{6}(W_y+bV),
\]
which simplifies to the stated formula. In particular $p=13/64$ for
the $2$ by $1$ rectangle, as recorded in \cite[Table 2]{J}.
\end{proof}

\end{document}